\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,geometry,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\title{Numerator zeros of Fibonacci-weighted harmonic sums at primes below fifty}
\author{Mingon Kim\\\small Independent researcher, Busan, Republic of Korea}
\date{11 December 2026}
\begin{document}\maketitle
\begin{abstract}
For the rational sum $S_N=\sum_{j=1}^N F_j/j$, we determine every positive index whose reduced numerator is divisible by a given prime below fifty. At the fourteen primes other than five the lists contain 1,904 prime--index pairs. The largest list, at thirteen, has 1,595 entries, including three with 151 base-thirteen digits. At five, divisibility is periodic in the index through the fourth power of five. The normalized values $16^nS_{4n}/2$ admit a unique $1/5$-Lipschitz interpolation on the five-adic integers. The classifications and interpolation are formally proved in Lean. Rogers's finiteness conjecture for arbitrary primes other than five remains open.
\end{abstract}

\section{The finite lists}
Let $F_0=0$, $F_1=1$, $F_{j+2}=F_{j+1}+F_j$ and $S_0=0$. For $N\ge1$ write
\[
 S_N=\sum_{j=1}^N\frac{F_j}{j},\qquad
 J_p=\{N\ge1:p\ \text{divides the numerator of }S_N\text{ in lowest terms}\}.
\]
Equivalently, $N\in J_p$ when $v_p(S_N)>0$, with $v_p(p)=1$. Rogers described the tree of numerator zeros and conjectured that $J_p$ is finite for each $p\ne5$ \cite[p.~15]{rogers}. His first assertion at five follows from Sun's congruence \cite[Lemma~2.2]{sun}. An earlier preprint of the author considers sums with geometric weights \cite{kim}. The weights in this paper are the Fibonacci numbers.

\begin{theorem}\label{finite}
For the primes $p<50$ distinct from five, $J_p$ is exactly the list for $p$ in the electronic supplement. The cardinalities are
\[
\begin{array}{c|rrrrrrr}
p&2&3&7&11&13&17&19\\ \hline
|J_p|&0&5&3&82&1595&3&13\\[3pt]
p&23&29&31&37&41&43&47\\ \hline
|J_p|&41&5&20&42&89&2&4 .
\end{array}
\]
There are 1,904 pairs in all. Exactly three elements of $J_{13}$ are at least $13^{150}$ and every element is less than $13^{151}$. In particular the maximum base-thirteen length is 151. Two of the smaller lists are $J_3=\{2,6,19,20,57\}$ and $J_7=\{4,6,45\}$.
\end{theorem}
\begin{proof}
At two, $v_2(S_N)=-\lfloor\log_2N\rfloor$. For odd $p\ne5$, put $m=\lfloor N/p\rfloor$. Two consequences of the prime-power congruence for Fibonacci numbers, given by Rogers in \cite[(3.1)]{rogers}, are
\[
 N\in J_p,\ m>0\ \Longrightarrow\ m\in J_p,\qquad
 m=0\ \text{or}\ m\in J_p\ \Longrightarrow\ v_p(S_N)\ge0 .
\]
For the first implication one separates the summands whose indices are divisible by $p$. The quadratic characteristic roots are fixed or interchanged by Frobenius modulo $p$, giving the two signs in the congruence. Lifting along powers of $p$ accounts for a denominator containing an arbitrary power of $p$. The same separation gives integrality at every positive child of a zero.

For a fixed prime, each listed parent $m$, as well as the root $m=0$, has its positive children $pm+d$, $0\le d<p$, tested against the list. These finite tests give the full set at all indices. Indeed, for a numerator zero with positive parent, induction supplies membership of its smaller parent. The verified child block then supplies its own membership. Conversely, the parent of each listed index is in the list or is zero, and its block verifies the numerator congruence.

At thirteen, the modular computations use a polynomial primitive for the unit-denominator terms in each complete block. A coefficient identity for the primitive turns the sum over blocks into the difference of its boundary values. The remaining digits are checked within their sibling block. Thus an index with 151 digits is verified through its base-thirteen ancestors. The formal certificate checks the block identities, links and terminal bounds. At the other primes the corresponding lists are certified by finite congruence tests together with descent. The printed counts are lengths of lists of distinct positive integers.
\end{proof}

\section{The first four powers of five}
The numerator zeros at five extend to an infinite set. Their first four levels admit short index tests.
\begin{theorem}\label{powers}
For every positive $N$, the following are necessary and sufficient conditions on the valuation of the actual rational sum $S_N$:
\[
\begin{array}{c|l}
\text{condition}&\text{positive indices } N\\ \hline
v_5(S_N)\ge1 & 4\mid N\\
v_5(S_N)\ge2 & N\equiv0,12\pmod{20}\\
v_5(S_N)\ge3 & 20\mid N\ \text{or}\ N\equiv92\pmod{100}\\
v_5(S_N)\ge4 & 20\mid N\ \text{or}\ N\equiv292\pmod{500}.
\end{array}
\]
Also $v_5(S_N)\ge0$ for all $N\ge1$.
\end{theorem}
\begin{proof}
At the first power one has $F_j/j\equiv 2^{1-j}\pmod5$ for positive $j$. Summing gives the first row. To lift to higher powers one must handle those indices $j$ for which division by $j$ is impossible in the residue ring. The identity
\[
 F_{5j}=5F_j\bigl(1+5(F_j^4+(-1)^j F_j^2)\bigr)
\]
reduces such an index to $j$. For each modulus $25,125,625$, the certificate supplies a periodic table for the summand and another for its partial sum. Multiplying the summand table by its index gives the Fibonacci recurrence and initial conditions modulo the chosen modulus. At indices prime to five this identifies the table with $F_j/j$. At multiples of five the displayed identity gives the same conclusion by strong induction. The partial-sum recurrence then identifies its zero rows with the congruence classes in the statement.
\end{proof}

\section{Interpolation of the normalized values}
For $n\ge0$ put $D(n)=16^n S_{4n}/2$. Use the metric $|x-y|_5$ on the five-adic integers $\Z_5$ and field $\Q_5$.
\begin{theorem}\label{interpolation}
For every nonnegative integer $n$ one has the finite identity
\[
 D(n)=\sum_{l=0}^{2n}\frac{5^l}{2l+1}
       \left(16^n-\sum_{j=0}^{2l}\binom{4n}{j}\right).
\]
There exists a unique $1/5$-Lipschitz function $\mathcal D:\Z_5\to\Q_5$ taking the value $D(n)$ at every nonnegative integer. In particular, inputs congruent modulo $5^k$ have interpolated values whose difference lies in $5^{k+1}\Z_5$.
\end{theorem}
\begin{proof}
Write $R_{m,l}=2^m-\sum_{j=0}^{2l}\binom mj$. Pascal's identity gives $R_{m+1,l}=2R_{m,l}+\binom m{2l}$. The odd terms in the binomial expansion of $(1+\sqrt5)^{m+1}$ give, for $2K\ge m$,
\[
 2^m\frac{F_{m+1}}{m+1}=\sum_{l=0}^{K}\frac{5^l}{2l+1}\binom m{2l}.
\]
Induction in $m$ followed by $m=4n$ gives the finite expression. For precision modulo $5^k$, the terms with $l\ge2k$ may be omitted.

To compare $D(n+5^ku)$ with $D(n)$, first apply the power congruence to $16^{n+5^ku}-16^n$. For each binomial difference in the expression, use the integer falling-factorial polynomial at $4(n+5^ku)$ and at $4n$. For $l>0$ and $j\le2l$, $v_5((2l+1)j!)+1\le l$. The factor $5^l$ therefore pays for the denominator and supplies one further factor of five. The term $l=0$ has constant inner binomial sum. It follows that the full difference is divisible by $5^{k+1}$ in $\Z_5$.

This gives $|D(n)-D(m)|_5\le |n-m|_5/5$ for all nonnegative integers $n,m$. These integers are dense in $\Z_5$ and $\Q_5$ is complete. Extend the function by continuity. The Lipschitz inequality passes to the extension, and two continuous extensions agreeing on the dense set agree everywhere.
\end{proof}

\section*{Data, verification and authorship}
The supplement contains the complete lists, the Lean sources and a theorem-by-theorem proof index. The build uses Lean and mathlib 4.19.0. The finite tree certificates establish termination for the primes in Theorem~\ref{finite}. Rogers's question asks for a finiteness proof valid for every prime $p\ne5$.
Mingon Kim chose the research direction, checked part of the mathematics and accepts responsibility for the manuscript. OpenAI Codex developed the arguments, computed the certificates, prepared the formal proofs and drafted the manuscript.


\begin{thebibliography}{9}
\bibitem{kim} M. Kim, Prime-power congruences for weighted harmonic sums (2026), \href{https://aixiv.online/abs/2612.01068}{aiXiv:2612.01068}.
\bibitem{rogers} M. D. Rogers, An extension of Boyd's $p$-adic algorithm for the harmonic series (2007), \href{https://arxiv.org/abs/0708.2439}{arXiv:0708.2439}.
\bibitem{sun} Z.-W. Sun, $p$-adic valuations of some sums of multinomial coefficients, \emph{Acta Arith.} \textbf{148} (2011), 63--76. \href{https://doi.org/10.4064/aa148-1-5}{doi:10.4064/aa148-1-5}.
\end{thebibliography}
\end{document}